\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={A sharp uniform bound for trilinear slice rank over finite fields},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 016. Research preprint. Lean proofs of all numbered results. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\ar}{\operatorname{ar}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\codim}{\operatorname{codim}}

\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 016 \quad / \quad PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink}A sharp uniform bound for trilinear\\[1mm] slice rank over finite fields\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 28 December 2026 \quad / \quad Version 2\par}
\end{center}
\begin{abstract}
Let $T$ be a trilinear form over a finite field. We prove that its slice rank is at most its analytic rank divided by $\log_2(4/3)$. This constant is best possible uniformly over finite fields. Nonzero forms over fields larger than the binary field satisfy a strict inequality. The binary bound and its generating function proof are due to wswaq. We extend that argument by scaling the rank exponent by the logarithm of the field size and the relative cost of two slice directions. This gives bounds for arbitrary positive slice costs even when every separated linear factor must be a contraction of $T$. We characterize equality in the weighted moment bound and sharpen it for unequal remaining prices. A second argument gives one distribution of decompositions controlling all three expected counts. Lean~4 proofs cover all numbered results.
\end{abstract}

\section{How many slices can a large zero set hide?}
Let $T:U\times V\times W\to\F_q$ be trilinear, with finite-dimensional inputs. Fixing $u$ gives a matrix $B_u:V\to W^*$ by $B_u(v)(w)=T(u,v,w)$. Its rank $R(u)$ tells us how often a second input kills the form. With independent uniform inputs,
\[
 \beta=\Pr[B_u(v)=0]=\E_u q^{-R(u)},\qquad r=\ar(T)=-\log_q\beta .
\]
This is the usual analytic rank. Averaging a nontrivial additive character of $T$ over $w$ gives one when $B_u(v)=0$ and zero otherwise, by translation. This also proves invariance under permutations.

A \emph{slice} is a product such as $\ell(u)A(v,w)$, with $\ell$ linear and $A$ bilinear, or either of its other two orientations. The least number summing to $T$ is $\sr(T)$. How large can this exact description be for a given $\beta$?

\paragraph{One bit predicts the constant.}
Take $T(u,v,w)=uvw$ over $\F_2$. Three of the four pairs $(u,v)$ kill it, so $r=\log_2(4/3)$ and one slice is necessary. For $n$ independent copies the probability is $(3/4)^n$ and exactly $n$ slices are necessary (\S\ref{sec:sharp}). The same constant works over every finite field.

\begin{theorem}\label{th:uniform}
For all such $T$,
\[
       \sr(T)\le \frac{\ar(T)}{\log_2(4/3)} \simeq 2.40942\,\ar(T).
\]
The bound holds even if each separated factor must be obtained by fixing the other two arguments of $T$. For $q>2$ and $T\ne0$ the inequality is strict.
\end{theorem}

\paragraph{Where the proof comes from.}
The binary inequality for ordinary slices and the central argument with two projected matrices and a maximum of a normalized generating function are due to wswaq \cite{goat}. Yang \cite[Theorems 1.1 and 3.2]{yang} proved the all-field bound $3r$ and the sharp mean-rank compression inequality. The main step here is to choose a single normalization that handles both field size and unequal costs. For example, when $q=4$, one unit of matrix rank contributes a factor $1/4$ to the bias. Counting it as two units in a binary generating function keeps the argument at $x=1/2$. We must also double the exponent on its comparison function. This makes the probability of the zero matrix fit the induction exactly.

Section~\ref{sec:moment} proves the stronger weighted estimate. Section~\ref{sec:sharp} explains optimality and the limits of equality. Section~\ref{sec:balance} gives a complementary guarantee on all three counts at once. The proofs use only finite-dimensional linear algebra, finite averages and elementary real inequalities.

\section{The weighted moment bound}\label{sec:moment}
Call a slice \emph{admissible} if its separated factor is $T(\,\cdot\,,v_0,w_0)$ or the corresponding contraction in another direction. Its bilinear factor is unrestricted. Write $S_{a,b,c}(T)$ for the minimum of $am+bn+ck$ over admissible decompositions, with $m,n,k$ slices separated in $U,V,W$ respectively. For existence, choose a basis of the span of all first-direction contractions from among those contractions. Expanding in this basis gives bilinear coefficients, by applying the dual coordinate functionals. This uses exactly
\[
 d=\dim\{B_u:u\in U\}
\]
slices, since the common kernel of the contractions is the kernel of $u\mapsto B_u$. The minimum exists for positive costs since bounded cost bounds all counts. If a cost is zero, use only that direction.

\paragraph{Why the contraction convention costs nothing.}
Starting from any ordinary decomposition, intersect the kernels of the separated factors in each direction. The result is a product of subspaces on which $T$ vanishes. Enlarge it to a maximal such product $U'\times V'\times W'$. Maximality gives
\[
 U'=\bigcap_{v\in V',\,w\in W'}\ker T(\,\cdot\,,v,w)
\]
and the analogous identities in the other directions. Each annihilator thus has a basis of contractions. Extend each basis to the full dual, expand $T$ in these three bases and group each nonzero coefficient by the first annihilator index it uses. Every term has such an index because $T$ vanishes on the product. This yields admissible slices with no increase in any of the three counts. We retain the convention to make the construction explicit.

\begin{theorem}\label{th:moment}
Let $a,b,c>0$ and put
\[
 L=\log_2 q,\qquad \alpha=\frac{b+c}{2a},\qquad
 s=\frac{S_{a,b,c}(T)}a,\qquad h(x)=\frac{1+x}{2}.
\]
For $0\le x\le1$, with $0^0=1$, we have
\begin{equation}\label{eq:m}
 Z(x):=\E_u x^{L\alpha R(u)}\ \le\ h(x)^{Ls}.
\end{equation}
In particular
\begin{equation}\label{eq:w}
 S_{a,b,c}(T)\le \frac{a\,r}{1-\log_2(1+2^{-2a/(b+c)})}.
\end{equation}
Any direction may be put first, so one may take the smallest of the three bounds.
\end{theorem}

Indeed $x=2^{-1/\alpha}$ makes the left side of \eqref{eq:m} equal to $q^{-r}$, and taking logarithms gives \eqref{eq:w}. Equal costs give Theorem~\ref{th:uniform} apart from strictness. For prices $(2,1,1)$ the bound is $2r/\log_2(8/5)$, about $2.95r$, compared with $4r$ from bounding the three expected counts separately.

\subsection{Two ways to remove a matrix}
Let $\mathcal B=\{B_u:u\in U\}$. A uniform $u$ gives a uniform member because the fibers have equal size. Fix $A=B_{u_0}$ of rank $\rho$. Write
\[
 V_A=\ker A,\qquad W_A=\{w:\lambda(w)=0\text{ for all }\lambda\in\im A\}.
\]
Both codimensions are $\rho$. Restricting $T$ in $V$ or in $W$ gives forms $T_V,T_W$. Their matrix ranks at $B=B_u$ are
\[
 j(B)=\rk(B|_{V_A}),\qquad i(B)=\rk(\pi B),\qquad
 \pi:W^*\to W^*/\im A .
\]
The identification for $W$ follows by restricting functionals to $W_A$.

\begin{lemma}\label{lem:lift}
The normalized costs of $T_V$ and $T_W$ are at least $s-b\rho/a$ and $s-c\rho/a$, respectively.
\end{lemma}
\begin{proof}
Take a decomposition on $V_A$. Every separated factor on $V_A$ extends to the same contraction of $T$ on $V$. Factors on the other inputs already use vectors of the original spaces. Extend bilinear factors linearly using a complement to $V_A$. The difference from $T$ vanishes for $v\in V_A$. Choose $\rho$ forms $T(u_0,\,\cdot\,,w_j)$ spanning the annihilator of $V_A$, and expand that difference in this basis. This costs $b\rho$. The same argument for $W_A$ costs $c\rho$.
\end{proof}

\begin{lemma}[Two projections]\label{lem:pair}
If $C=B-A$, then $\rk B+\rk C\ge \rho+i(B)+j(B)$.
\end{lemma}
\begin{proof}
The rank lost by projecting $B$ is $\dim(\im B\cap\im A)$. This intersection contains $A(\ker C)$, since $B$ agrees with $A$ there. The latter space has dimension
\[
 \dim\ker C-\dim(\ker C\cap V_A)
       =\rho-\rk C+\rk(C|_{V_A})=\rho-\rk C+j(B).
\]
Rearranging gives the result.
\end{proof}
This is the rank-of-a-sum inequality in \cite[p.~451]{ms}, in the form used by Yang \cite[Lemma 3.1]{yang}. The reason for using both projections is that one alone can lose no rank.

\subsection{The induction and the zero matrix}
We prove \eqref{eq:m} simultaneously for all $x$ by induction on the sum of input dimensions. The zero tensor gives equality. Otherwise $0<s\le d$. It suffices to treat $0<x\le1$ and use continuity. Choose $A,B$ independently and uniformly in $\mathcal B$. Then $B,C=B-A$ are also independent and uniform, since the change of variables is bijective. Put
\[
    t=h(x^2),\qquad y=x/t.
\]
We have $t\ge x$ since $(1-x)^2\ge0$, so $y\le1$. The algebra that will close the induction is
\begin{equation}\label{eq:id}
     t\,h(y)=(t+x)/2=h(x)^2 .
\end{equation}

Fix a nonzero $A$. By Lemma~\ref{lem:pair}, Cauchy--Schwarz and induction on the two restrictions,
\begin{align*}
 \E_B x^{L\alpha(\rk B+\rk C)}
 &\le x^{L\alpha\rho}
     \left(\E_B (x^2)^{L\alpha i(B)}\ \E_B (x^2)^{L\alpha j(B)}\right)^{1/2}\\
 &\le x^{L\alpha\rho}
      \left(t^{L(s-c\rho/a)}t^{L(s-b\rho/a)}\right)^{1/2}
    =t^{Ls}y^{L\alpha\rho}.
\end{align*}
Both restrictions have smaller ambient dimension and the same costs. Their matrices are obtained from the same uniform first input. Independence of the two projections is unnecessary. The exponents in the second line are valid even if one is negative, since $0<t\le1$. This line explains the choice of $\alpha$. The square root averages exactly the two prices lost on lifting.

At $A=0$ the conditional expression is $Z(x^2)$ and neither restriction reduces the dimension. The probability of this event is $p=q^{-d}$. Averaging and replacing the zero term by its actual value gives
\begin{equation}\label{eq:rec}
     Z(x)^2\le t^{Ls}Z(y)+p\bigl(Z(x^2)-t^{Ls}\bigr).
\end{equation}
Set $D(x)=Z(x)/h(x)^{Ls}$. Divide by $h(x)^{2Ls}$ and apply \eqref{eq:id} to get
\begin{equation}\label{eq:max}
 D(x)^2\le D(y)+\frac{p}{h(y)^{Ls}}\bigl(D(x^2)-1\bigr).
\end{equation}
Here the factor $L$ matters a second time. Since $h(y)\ge1/2$,
\[
   h(y)^{Ls}\ge 2^{-Ls}=q^{-s}\ge q^{-d}=p.
\]
By continuity \eqref{eq:max} holds at zero too. Let $M$ be the maximum of $D$ on $[0,1]$. We have $M\ge D(1)=1$. At a maximizer the right side is at most $M+(M-1)$ because the multiplier lies in $[0,1]$. Thus $(M-1)^2\le0$. This proves Theorem~\ref{th:moment}.

If $T\ne0$, $q>2$ and $0<x<1$, take any nonzero $A$ and $B=\lambda A$ for $\lambda\notin\{0,1\}$. In Lemma~\ref{lem:pair} the left side is $2\rho$ and the right side is $\rho$. This positive-probability event makes \eqref{eq:rec} strict. Since $D$ is everywhere at most one, \eqref{eq:max} now gives $D(x)<1$, proving the strict part of Theorem~\ref{th:uniform}. No dimension-independent gap for a fixed larger field follows from this argument.

\section{Unequal costs and the equality cases}\label{sec:sharp}

\subsection{When the two remaining prices differ}
The parameter $\alpha$ forgets the difference between $b$ and $c$. One more application of the two projections recovers some of that information. For $p>1$ let $p'=p/(p-1)$ and put
\[
  g=h(x^p)^{1/p},\qquad j_*=h(x^{p'})^{1/p'},\qquad
  \eta=(b-c)/(b+c).
\]
\begin{proposition}\label{prop:holder}
For $0<x<1$,
\[
 Z(x)\le \left(\frac{g j_*+x(j_*/g)^\eta}{2}\right)^{Ls/2}.
\]
For $s>0$ and $b\ne c$ some $p$ gives a strict improvement over \eqref{eq:m}.
\end{proposition}

\begin{proof}
Apply H\"older with exponent $p$ on $j(B)$ (the $V$ restriction) and $p'$ on $i(B)$. Theorem~\ref{th:moment} is now available even for $A=0$. The conditional expectation on the left of the induction calculation is at most
\[
 x^{L\alpha\rho}\,g^{L(s-b\rho/a)}j_*^{L(s-c\rho/a)}
 = (g j_*)^{Ls} w^{L\alpha\rho},\qquad
 w=x/(g^b j_*^c)^{2/(b+c)} .
\]
Both $g,j_*$ are at least $\sqrt{x}$ by the arithmetic-geometric mean inequality. Hence $w\le1$. Averaging gives $Z(x)^2\le(gj_*)^{Ls}Z(w)$, and applying \eqref{eq:m} at $w$ proves the formula.

At $p=2$ the base in parentheses is $h(x)^2$. The derivative of $\log g$ is positive, since $z\mapsto\log h(x^z)$ is strictly convex, vanishes at zero and thus has derivative at $p$ strictly larger than its secant slope from zero. At $p=2$, $dp'/dp=-1$. Thus $\log j_*$ has the opposite derivative. The first term $gj_*$ is stationary and the second term has nonzero derivative if $\eta\ne0$. Moving $p$ slightly in the decreasing direction proves strict improvement.
\end{proof}

\subsection{Which forms attain the moment bound?}
We give the weighted version of the binary diagonal argument in \cite{goat}.
\begin{theorem}\label{th:eq}
For $T\ne0$ and $0<x<1$ equality in \eqref{eq:m} holds precisely when $q=2$, $b=c=a/k$ for a positive integer $k$ and, after independent basis changes and ignoring unused coordinates,
\begin{equation}\label{eq:block}
    T=\sum_{i=1}^{d} u_i\left(\sum_{\ell=1}^{k} v_{i\ell}w_{i\ell}\right).
\end{equation}
\end{theorem}
\begin{proof}
Divide all prices by $a$, so that $a=1$ and the optimum is $s>0$. Strictness for larger fields and Proposition~\ref{prop:holder} force $q=2$ and $b=c$. We first recover the rank distribution from equality at a single point. We then use the cost of a decomposition to see why the matrices of smallest positive rank must occupy disjoint blocks.

\smallskip\noindent\emph{Recovering the ranks.}
If $D(x)=1$, then $D(x^2)=1$ by \eqref{eq:max}, since $D\le1$ and the multiplier is positive. Consequently equality holds along $z_n=x^{2^n}\to0$. Only the zero matrix contributes in the limit, giving $2^{-d}=2^{-s}$ and hence $s=d$. Multiplying \eqref{eq:m} at equality by $2^d$ gives
\[
  \sum_{B\in\mathcal B} z_n^{b\,\rk B}=(1+z_n)^d.
\]
Compare equal powers on the two sides. If the coefficients differed, divide the difference by the smallest power with a nonzero coefficient and let $n$ tend to infinity. The resulting limit would be nonzero. Thus the exponent one occurs exactly $d$ times on the left and no positive exponent is smaller. In particular $k=1/b$ is a positive integer and exactly $d$ matrices have minimum positive rank $k$.

\smallskip\noindent\emph{Why the blocks are disjoint.}
Suppose $\mathcal N\le\mathcal B$, $X\le V$ and $P\le W^*$ satisfy $B(X)\subseteq P$ for every $B\in\mathcal N$. Then $T$ vanishes on the product of the preimage of $\mathcal N$ in $U$, the space $X$, and the annihilator of $P$. The first space has codimension $d-\dim\mathcal N$. Expanding as in Section~\ref{sec:moment} gives
\[
  d=s\le d-\dim\mathcal N+\frac{\codim X+\dim P}{k},
  \qquad k\dim\mathcal N\le\codim X+\dim P.
\]

Take a maximal independent family $A_1,\ldots,A_t$ of rank-$k$ matrices in $\mathcal B$ and let $\mathcal N$ be its span. With $X=V$ and $P=\sum_i\im A_i$, the last inequality gives $\dim P\ge kt$. Each image has dimension $k$, so their sum is direct. With $X=\bigcap_i\ker A_i$ and $P=0$, it gives $\codim X\ge kt$. This is the rank of the map
\[
  V\longrightarrow\prod_{i=1}^t\im A_i,\qquad v\longmapsto (A_i v)_i .
\]
The target has dimension $kt$, so this map is onto. In particular a sum of any $j$ distinct $A_i$ has rank $jk$: we can prescribe the $j$ outputs independently and their images sum directly.

Every minimum matrix lies in $\mathcal N$ by maximality. Over $\F_2$ it is a sum of distinct $A_i$, so it must be a single $A_i$. Hence $t=d$ and these matrices form a basis of $\mathcal B$. Use the coefficients of $B_u$ in that basis for the $u_i$. Choose a basis in each $\im A_i$ and take the coordinates of $A_i v$ for the $v_{i\ell}$. Evaluating those basis functionals on $w$ gives the $w_{i\ell}$. Each coordinate map is onto, the last by directness of the images. Completing the coordinate systems gives \eqref{eq:block}.

Conversely, the displayed expansion uses $d$ admissible first-direction slices. In any decomposition with $m<d$ first-direction slices, restrict their factors to the $d$ displayed coordinates and kill them. Some vector in their common kernel has at least $d-m$ nonzero coordinates, by prescribing ones on a full-rank set of coordinates of that kernel. Evaluation there leaves rank at least $k(d-m)$, while each remaining slice has rank at most one. Thus $s=d$, even without admissibility. A uniform first input gives rank $k$ times the number of ones among $d$ independent bits. This gives exactly $Z(x)=h(x)^d$.
\end{proof}

Taking $k=1$ proves optimality across fields. Taking arbitrary $k$ proves sharpness of \eqref{eq:w} for every ratio $a:b:c=k:1:1$. With $d=1$ and prices $(k,1,1)$ the optimal cost is $k$ and $r=1-\log_2(1+2^{-k})$. Thus even a bound of the form $C(a+b+c)r$ needs $C\ge1$ as $k$ grows.

\section{One distribution for all three counts}\label{sec:balance}
The moment bound selects a decomposition for specified costs. There is also a randomized construction independent of prices. This is a refinement of Yang's average-rank proof \cite{yang} and the conditioning in Lampert and Moshkovitz--Zhu \cite{lam,mz}.

\begin{proposition}\label{prop:bal}
Let $\mu_U$ be the mean of $R(u)$ on uniform pairs $(u,v)$ with $B_u(v)=0$. Define $\mu_V$ there using the rank in $u$ for fixed $v$. There is a finite distribution on admissible decompositions with
\[
   \E m\le\mu_V,\qquad \E n\le\mu_U,\qquad \E k'\le\mu_U,
   \qquad \mu_U,\mu_V\le r ,
\]
where $m,n,k'$ are the three counts. Thus every nonnegative price triple admits a decomposition costing at most $(a+b+c)r$.
\end{proposition}

\begin{proof}
First consider any uniform linear space of maps $V\to W^*$ of mean rank $\mu$. Choose any nonzero member $A$ and toss a fair coin. Restrict either $V$ to $V_A$ or $W$ to $W_A$. The new mean ranks sum to at most $2\mu-\rho$ by Lemma~\ref{lem:pair}, since $B-A$ is uniform when $B$ is. The new space has the uniform law by equal fibers. Each side pays $\rho/2$ in expectation and the expected decrease of the mean rank is at least $\rho/2$. Repeat on the chosen restriction. Each step strictly reduces the sum of dimensions. Summing expected decreases until every map is zero bounds each expected codimension by $\mu$.

Now draw $v_0$ from the second marginal of a uniform vanishing pair. Restrict $U$ to $U_0=\ker(T(\,\cdot\,,v_0,\,\cdot\,))$, treating the output as a functional on $W$. Its expected codimension is $\mu_V$. Given $v_0$, the first coordinate is uniform in $U_0$. Apply the coin procedure to the maps $B_u$ for $u\in U_0$. The average of their conditional mean ranks over $v_0$ is $\mu_U$. Finally the number of partners of $u$ is $|V|q^{-R(u)}$. Thus on the vanishing pairs $\E q^{R(u)}=1/\beta=q^r$, giving $\mu_U\le r$ by convexity. Interchange $U,V$ for $\mu_V$.

Each outcome leaves a product of subspaces on which $T$ vanishes. Reverse the restrictions, starting with the zero decomposition and using Lemma~\ref{lem:lift} at each step, including the initial kernel in the permuted orientation. The resulting counts are bounded by the accumulated codimensions. Averaging the weighted cost proves the last assertion.
\end{proof}

For the binary product $uvw$, the pair $(u,v)$ is uniform on $(0,0),(0,1),(1,0)$. When $v_0=1$, the first restriction costs one. Otherwise the coin charges one to either remaining side. Each direction has mean $1/3$. No deterministic choice can keep every count below $r<1$.

\section{Comparison and verification}
\paragraph{Previous bounds.}
The linear relation in order three has a substantial history \cite{akz,cm}. Lampert \cite[Theorem 1.2 and Question 2.4]{lam} gives an elementary $5r+4\log_q(r+1)+29$ proof with contractions and asks for $3r+o(r)$. Moshkovitz and Zhu \cite[Lemma 6.2 and Corollary 1.5]{mz} combine weighted fiber selection with a symbolic-rank comparison to get $(3+2/(q-1))r$. Yang \cite{yang} obtains $3r$ with strictness for nonzero forms. Tomar \cite[Theorem 1.1 and Corollary 1.2]{tom} gives geometric and tensor-dependent estimates, including $5r/[2(1-\log_q2)]$ for $q\ge3$. Chen and Ye \cite{cy} address partition rank at arbitrary order. The prices here are additive, unlike the power objective in \cite[Definition 3]{clz}.

\paragraph{Scope.}
The sharp binary comparison and ordinary binary diagonal equality case appear in the public discussion \cite{goat}. The all-field rescaling, unequal-cost estimates and weighted block characterization above extend that argument. The mean-rank argument in Section~\ref{sec:balance} is included to explain the stronger quantifier on expected counts. These results concern order three. They identify a uniform constant, without giving the best constant at each larger field.

\paragraph{Verification and contributions.}
\href{https://github.com/bugduino/astra-papers/tree/main/papers/016-trilinear-rank/lean}{Lean~4.19.0 proofs} cover all seven numbered results, the sharp examples and the formula for analytic rank in terms of character bias. They represent $T$ as a bilinear map into $W^*$ and recover the scalar formula in \eqref{eq:block} with three surjective coordinate maps. The finite computations are supplementary. This is a research preprint without peer review. William Bergamo set the research direction, designed and refined the prompts, redirected the investigations and requested independent challenges and literature checks. OpenAI Astra generated much of the mathematical development, text, code and formal proofs, including the adaptations of \cite{goat}.

\end{document}